\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\MOD}{\mathrm{MOD}}
\newcommand{\THR}{\mathrm{THR}}
\newcommand{\e}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{An exponential lower bound for exact parity-of-threshold solvers of a shallow quantum search problem}
\author{Chapman Voris\\[3pt]\small\href{mailto:clearspring3research@gmail.com}{\texttt{clearspring3research@gmail.com}}}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
We give a search problem solvable exactly in classically controlled
$\mathsf{QNC}^0$ for which every exact parity-over-threshold circuit
requires exponentially many threshold gates, even with arbitrary real
weights. The same asymptotic bound holds for near-exact solvers
whose failure probability under uniform inputs is at most
$2^{-(2-a)k-1}$, where the input length is $2k$ and
$a=(1+\sqrt{2})/2$. We compose order-three teleportation with disjoint two-bit
ANDs. An alternating character reduces the joint validity equation to
a comparison between a full character and threshold-masked characters
on roughly half the coordinates or fewer. We bound the spectral value
of each masked term by splitting the comparison into dyadic rectangles.
\end{abstract}

\section{The relation and the separation}
Bravyi, Gosset and K\"onig \cite{bgk} established a shallow quantum
advantage over bounded-fan-in classical circuits. Subsequent work
includes separations against biased threshold models \cite{gk,osm}.
De Oliveira and Hsieh \cite[Section 1.4]{oh} ask how far quantum
search advantage extends toward $\mathsf{ACC}^0$ and $\mathsf{TC}^0$.
We address a restricted threshold model with arbitrary weights at
the bottom and only parity processing above. The full questions remain
outside the scope of this result.

Following \cite[Section 1]{cr}, a classically controlled
$\mathsf{QNC}^0$ circuit starts with polynomially many zero-state
qubits, applies constantly many layers of disjoint gates from a fixed
finite set of one- and two-qubit gates, and measures in the computational
basis. The layout is input-independent. Each gate depends on at most
constantly many classical input bits, and each bit controls at most
constantly many gates.

Use the order-three teleportation relation of Caha and Coiteux-Roy
\cite[Definition 3.1]{cr}. The input here is a pair
$x,y\in\{0,1\}^k$, $k\ge1$. Put $z_i=x_i y_i$ for $0\le i<k$.
Only $x,y$ are supplied. Write $H$ for Hadamard, $S=\mathrm{diag}(1,i)$
and set $A=HS$, $B=SHS^\dagger=(Y+Z)/\sqrt2$.
Output $k+1$ Pauli labels $P_j$ modulo phase. Accept exactly when
\begin{equation}\label{trace}
 \Tr(P_0 A^{z_0} P_1 A^{z_1}\cdots P_{k-1} A^{z_{k-1}}P_k B)\ne0 .
\end{equation}
Encode $I,X,Y,Z$ respectively by $(0,0),(1,0),(0,1),(1,1)$.
The problem has $2k$ input and $2k+2$ output bits.

\begin{theorem}\label{main}
This relation has an exact, linear-size, classically controlled
$\mathsf{QNC}^0$ solver. Any exact $\MOD_2\circ\THR$ solver requires
\[
 s\ge 2^{\e k-O(\log k)},\qquad
 a=\frac{1+\sqrt2}{2},\quad
 \e=\frac{(a-1)^2}{2a}\simeq0.01777 .
\]
Here $s$ counts all distinct bottom gates across all outputs, allowing
sharing. Each bottom gate tests an arbitrary real affine form on the
original input bits against zero. Above them we allow parity gates of
any depth and fan-in, free negations, constants and direct input wires.
\end{theorem}

\paragraph{Quantum construction.}
Use the cyclic Bell-pair circuit of Caha, Coiteux-Roy and Koenig
\cite{cck,cckn} in the form of \cite[Figure 2]{cr}. Prepare $k+1$
Bell pairs in parallel. Apply $U_j=A^{z_j}$ for $j<k$ and $U_k=B$
to one half of each pair. Each choice reads at most two classical bits,
each used once. Measure adjacent halves cyclically in the Bell basis.
Explicitly use amplitudes $(U_j)_{u_j v_j}/\sqrt2$ and the Bell bra
on $(v_{j-1},u_j)$ with coefficients $(P_j)_{v_{j-1}u_j}/\sqrt2$
(indices cyclic). These bras are orthonormal by Pauli orthogonality.
Summing the indices contracts the cycle to $2^{-(k+1)}$ times the
trace in \eqref{trace}. Thus every observed string is valid. Bell
readout labels can be encoded with a fixed local basis change.
All stages have constant depth and require no feedback.

\section{From joint validity to a matrix identity}
We recall the trace calculation of \cite[Section 3.1, Eqs.~(16)--(22)]{cr}.
Use $\F_4=\F_2[\alpha]/(\alpha^2+\alpha+1)$. Label a pair of bits
$(u,v)$ by $p=u+\alpha v$ and denote its Pauli by $P(p)$.
Modulo phases Pauli multiplication is addition. Conjugating by $A$
cycles $X,Y,Z$ up to sign, so it multiplies labels by $\alpha$.
Write $r_j=\sum_{i<j}z_i$ and $r=r_k$, with exponents modulo three.
Moving the Paulis to the left gives $P(\mu)A^r B$ up to phase, where
$\mu=\sum_{j=0}^k\alpha^{r_j}p_j$.
Since $A^3\propto I$ and $BAB\propto A^{-1}$, we have
$A^rB\propto A^{-r}BA^r$. Cyclicity reduces the trace to that of
$P(\nu)B$ up to phase, for $\nu=\alpha^r\mu$.
This is nonzero exactly for $\nu=\alpha,\alpha^2$, equivalently
$\nu+\nu^2=1$. Hence joint validity is precisely
\begin{equation}\label{joint}
 1=\sum_{j=0}^k\left(\alpha^{r+r_j}p_j+
                       \alpha^{-(r+r_j)}p_j^2\right).
\end{equation}
Both $p_j=u_j+\alpha v_j$ and $p_j^2=u_j+\alpha^2v_j$ are linear
combinations of the two output bits. No output bit needs to be forced.

\paragraph{Alternating multiplier.}
We adapt the sign-changing multiplier and cancellation in both
conjugate terms from Caha and Coiteux-Roy \cite[Section 3.3]{cr}.
Index matrices by $x,y$ and put
$K_c(x,y)=\alpha^{\sum_i c_i x_i y_i}$ for $c\in\F_3^k$.
Set $h_i=(-1)^i$, $M=K_h$ and $d_{ji}=1+\mathbf1_{i<j}$.
Multiplying \eqref{joint} by $M$ pointwise gives, for every exact solver,
\begin{equation}\label{matrix}
 M=\sum_{j=0}^k (K_{h+d_j}\circ p_j + K_{h-d_j}\circ p_j^2),
\end{equation}
where $\circ$ denotes entrywise product and labels are now matrices.
On $[0,j)$ and $[j,k)$ the vector $d_j$ is constant separately,
taking values $-1,+1$. In either interval of length $m$ at least
$\lfloor m/2\rfloor$ entries cancel for either sign. Thus
\[
 |\mathrm{supp}(h\pm d_j)|\le
 \lceil j/2\rceil+\lceil(k-j)/2\rceil\le\lfloor k/2\rfloor+1 .
\]
This bound is simultaneous over all positions and both conjugates.

\section{The spectral estimate}
Work over $\overline{\F}_2$ containing $\F_4$. Use a single spectral
point $\Phi$ at the four corners of a unit square, with row sites on
the left and column sites on the right. Write
\[
 C_D=\sum_{x,y}D_{xy}\,e_x\otimes e_y\otimes e_x\otimes e_y,
 \qquad V(D)=\Phi(C_D)
\]
in top-left, top-right, bottom-left, bottom-right order.
We invoke OpenAI's spectral plane and rectangle theorems
\cite{plane,fourier} as stated in Tomar \cite[Section 2, Theorems
2.4--2.5 and Eq.~(3)]{tomar}. The following are the precise inputs.
\begin{itemize}
\item Local linear restrictions cannot increase $\Phi$. In particular
row and column deletion, masking by a Cartesian rectangle and zero
padding do not increase $V$. Zero padding preserves it by projection
back. Nonzero scalars preserve it by invertibility.
\item $V$ is subadditive since $C$ is linear and a tensor sum is a
restriction of a direct sum. It is multiplicative on Kronecker products
by regrouping local indices.
\item For any $m\times m$ matrix, $V(D)\le m^a$. Indeed the square has
half-perimeter two and the universal log-price bound is
$(1+\sqrt2)\log_2 m$. For $J_m$ all ones, $V(J_m)=m$ since its tensor
is two vertical $m$-wires of length one.
\item By \cite[Theorem 4.2]{tomar}, a Kronecker product of invertible
$2\times2$ matrices with no zero entries attains the universal bound.
\end{itemize}
Each active coordinate of $K_c$ contributes the factor
$\left(\begin{smallmatrix}1&1\\1&\alpha^{c_i}\end{smallmatrix}\right)$
with nonzero determinant. An inactive coordinate contributes $J_2$.
Thus, writing $m=|\mathrm{supp}(c)|$, we have
\begin{equation}\label{prices}
 V(K_c)=2^{k+(a-1)m},\qquad V(M)=2^{ak}.
\end{equation}

\begin{lemma}\label{mask}
For $m\le\lfloor k/2\rfloor+1$ and any single real threshold gate $G$
on $x,y$,
\[
 V(K_c\circ G)\le 2^{a-1}(k+1)2^{(a-\e)k}.
\]
\end{lemma}
\begin{proof}
We use the dyadic comparison split of Tomar \cite[Lemma 6.3]{tomar}.
Write $G=[L(x)\ge R(y)]$ by splitting its affine form. Sort the
$2^{k+1}$ tagged row and column scores together in increasing order,
placing columns before rows on ties (reverse this for strict
comparison). Order equal scores of the same type arbitrarily.
Recursively bisect this list into equal halves. At each node take
the rows in its right half and columns in its left half as one
rectangle, omitting empty products. Each accepted pair belongs to
exactly one rectangle, at its first split. Rejected pairs belong to
none. At depth $t=0,\ldots,k$ there are at most $2^t$ rectangles,
each with $u$ rows and $v$ columns where independently
$u,v\le 2^{k-t}$. The halves need not have equal numbers of either type.

For a rectangle $U\times W$, project the row legs of $C_{K_c}$ onto
$U$ and the column legs onto $W$. By restriction and \eqref{prices}
the value is at most $2^{(1+a)k/2+a-1}$. Independently, delete zero
rows and columns, relabel and pad the resulting $u\times v$ block
with zeros to a square of side $2^{k-t}$. The universal bound gives
$2^{a(k-t)}$ even if this block has full rank. No rank-one estimate
is applied to the masked block.

Subadditivity bounds the whole depth by
\[
 2^{a-1}\,2^{\min\{t+(1+a)k/2,\ ak-(a-1)t\}} .
\]
The increasing and decreasing affine functions meet at
$t_*=(a-1)k/(2a)$ with value $(a-\e)k$. In particular all depths
$t\ge k/10$ already save at least $(a-1)k/10$ in the second bound.
Summing the $k+1$ levels proves the claim.
\end{proof}

\section{Counting gates and failures}
\begin{proof}[Completion of Theorem \ref{main}]
Every parity network is affine over $\F_2$ in its inputs by induction
on its gates. Enlarge the list of $s$ bottom gates by the $2k$ raw
input bits and the constant one, all threshold functions. Write
$L=s+2k+1$. Each $p_j$ and $p_j^2$ is an $\F_4$-linear combination
of at most $L$ such matrices, regardless of upper depth or sharing.
For $D$ failed input pairs add to the right of \eqref{matrix} a
correction supported on those pairs. Each single entry has value at
most one by the pure tensor normalization. Lemma \ref{mask} gives
\begin{equation}\label{count}
 2^{ak}\le D+2(k+1)L\,2^{a-1}(k+1)2^{(a-\e)k}.
\end{equation}
For exact solvers $D=0$, so $s\ge 2^{\e k-a}/(k+1)^2-2k-1$.
This proves the asserted asymptotic bound.
\end{proof}

\paragraph{Limits.}
The explicit lower bound on $s$ above first becomes positive at
$k=1973$, so it is nontrivial only from roughly $k=2000$ onward.
The same exponent holds if $D\le 2^{ak-1}$, i.e., uniform failure
probability at most $2^{-(2-a)k-1}$. Randomized circuits with this
average guarantee admit a fixing of coins with at most that many
failures. This argument does not establish constant-error hardness.
Modulo three is easy. Use $k$ AND thresholds for $z_i$, set
$p_j=0$ for $j>0$ and take $p_0=\alpha^{1-r}$. Then $\nu=\alpha$.
Each bit is the complement of one residue test of $\sum_i z_i$
modulo three, implementable with a constant shift and free negation.
No general threshold top gate lower bound follows.

\paragraph{Remark on conjunctions.}
The lemma extends to a product of $d$ thresholds for fixed $d$.
Inside each surviving rectangle of side bounds $2^h$ pad each list
to $2^h$ with dummy items and repeat the comparison split for the
next gate, discarding dummies. For a depth tuple $(t_1,\ldots,t_d)$
of sum $T$, induction gives at most $2^T$ disjoint rectangles with
both sides at most $2^{k-T}$. Apply the same minimum at $T$ and sum
over at most $(k+1)^d$ tuples. Thus parity of $s$ such conjunctions
still requires $s\ge 2^{\e k-O_d(\log k)}$ when counting conjunctions.
If counting only shared threshold gates, expanding all degree-$d$
monomials instead gives exponent $\e/d$ up to logarithmic losses.

\paragraph{Remark on fixed powers of two.}
We specialize Tomar's polynomial reduction \cite[Lemma 6.5]{tomar}.
Over $\F_2$, bit $i$ of the weight of Boolean inputs equals the
elementary symmetric polynomial of degree $2^i$, by comparing the
coefficient of $t^{2^i}$ in $(1+t)^{\mathrm{weight}}$ using binary
factorization. A zero test modulo $2^r$ multiplies the complements
of the lowest $r$ bits, hence has degree at most $d=2^r-1$.
Repeated wires and constant shifts do not increase degree after
Boolean reduction. For fixed $r$ this gives the preceding
$\e/d$ exponent for one $\MOD_{2^r}$ layer over thresholds,
even with subsequent parity processing.

\section{Provenance and checks}
The teleportation construction originates in \cite{cck,cckn}.
The relation on $z$ and its trace identity are from \cite{cr},
which proves average-case hardness for $\mathsf{AC}^0[2]$.
De Oliveira and Hsieh \cite[Section 5]{oh} use whole-block character
frequencies in a direct search lower bound for prime modular circuits.
The contributions we propose here are the composition with disjoint
ANDs and the masked-character estimate of Lemma~\ref{mask}.
The cancellation step adapts \cite[Section 3.3]{cr}, and the spectral
bounds come from \cite{plane,fourier,tomar}. Tomar's Theorem 6.10 treats scalar
inner-product residue tests against modular gates over thresholds.
Here the threshold matrices carry different residual characters,
and the bound applies to every valid choice of the entire output.
De Oliveira, Subramanian, Mendes and Hsieh \cite{osm} study biased
threshold circuits of constant depth and noisy qudit solvers.
Our bottom gates allow arbitrary real weights and offsets, while
the upper computation is affine over $\F_2$ and the error regime
is near-exact. These statements have different hypotheses.
The spectral theorems are imported results from preprints.

\paragraph{Methodology and AI use.}
OpenAI GPT-6, operating through Codex, searched the literature,
identified the AND composition, developed the masked-character
estimate and the proof of the lower bound, and drafted and revised
the manuscript. It also checked the proof steps against the cited
results and wrote and ran the finite verification script described
below. Grok (xAI) reviewed the proof. Neither the AI review nor
the finite checks constitute formal verification.

\paragraph{Finite verification.}
Run \texttt{python3 anc/check.py}. For $1\le k\le6$
the script enumerates every $z$ and every Pauli string. This covers
all $(x,y)$ for the trace check because \eqref{trace} and
\eqref{joint} factor through $z$. It compares direct Gaussian-integer
matrix multiplication (dropping nonzero normalization factors and
using $XZ$ for $Y$ up to phase) with the field trace. It also counts
active coordinates for both signs at every cut. The run recorded in
\texttt{anc/checks.log} had no discrepancies.
\[
\begin{array}{r|rrrrrr}
 k&1&2&3&4&5&6\\\hline
 \text{trace cases}&32&256&2048&16384&131072&1048576\\
 \text{maximum active}&1&2&2&3&3&4
\end{array}
\]
These checks do not test the spectral inputs or the asymptotic bound.

\end{document}